\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{microtype}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}

\newcommand{\diam}{\operatorname{diam}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\cone}{\operatorname{cone}}
\newcommand{\opnorm}[1]{\|#1\|_{\mathrm{op}}}

\title{An 86-Part Borsuk Cover in Eight Dimensions}

\author{Toru Tanaka\\
\small ORCID: \href{https://orcid.org/0009-0000-1892-9641}{\nolinkurl{0009-0000-1892-9641}}}

\date{December 2026}

\begin{document}

\maketitle

\begin{abstract}
Let $b(n)$ denote the $n$-dimensional Borsuk number, the least integer $m$ such that every bounded subset of $\R^n$ of positive diameter $D$ can be partitioned into $m$ subsets of diameter strictly less than $D$.
We prove that every bounded subset of $\R^8$ of positive diameter $D$ can be partitioned into at most $86$ subsets, each of squared diameter at most $(599{,}677 / 600{,}000)\,D^2$.
In particular, $b(8) \le 86$ and the eight-dimensional $86$-part diameter constant satisfies $d_{8,86} \le \sqrt{599{,}677 / 600{,}000} < 0.999731$.
This improves Tolmachev's November 2026 bound $b(8) \le 89$ (\texttt{arXiv:2611.16775}) and Lassak's classical bound $b(8) \le 129$.
Following Lassak, we enclose any rescaled unit-diameter set in the lens $L = B(0, 2/3) \cap B((2/3)e_8, 1)$ via Jung's theorem and split $L$ horizontally at height $t = 81/200$.
Instead of keeping the upper cap as one piece, we partition it into eight regular-simplex normal cones in $\R^7$, establishing a uniform inner-product lower bound of $-7/9$ via a rank-one-shifted positive definite metric.
Cutting at $t = 81/200$ increases the angular tolerance of the lower layer enough to accommodate the $78$-region normal partition of $\{\pm (59/25) e_i\}_{i=1}^7 \cup H_7$ from Tolmachev's Proposition~5.2.
We prove the lower-layer angular bound $-\mu = -61/1000$ directly through an exact finite rational polytope certificate on $12$ coordinate-region vertices and $15$ half-cube vertices.
Every inequality in the proof uses exact rational arithmetic and is independently checked by two standard-library Python verifiers.
\end{abstract}

\section{Introduction and main result}
\label{sec:intro}

For an integer $n \ge 1$, the \emph{Borsuk number} $b(n)$ is the smallest positive integer $m$ such that every bounded subset $X \subset \R^n$ of positive diameter $D = \diam(X)$ can be partitioned into $m$ subsets, each of diameter strictly less than $D$.
Quantitatively, let $d_{n, m}$ denote the infimum of all $\lambda > 0$ such that every bounded subset $X \subset \R^n$ of positive diameter $D$ can be partitioned into $m$ subsets of diameter at most $\lambda D$.
Thus $d_{n, m} < 1$ implies $b(n) \le m$.

Borsuk~\cite{borsuk1933} proved $b(n) \ge n + 1$ for all $n \ge 1$ and $b(2) = 3$, and asked whether $b(n) = n + 1$ holds in every dimension.
The answer is affirmative in dimension $3$, where $b(3) = 4$~\cite{perkal1947,eggleston1955,grunbaum1957}.
In high dimensions, Kahn and Kalai~\cite{kahnkalai1993} disproved Borsuk's conjecture for $n = 1{,}325$ and all $n > 2{,}014$, establishing exponential lower growth $b(n) \ge (1.203\dots)^{\sqrt{n}}$.
Subsequent two-distance constructions lowered the counterexample dimension to $n = 65$ (Bondarenko~\cite{bondarenko2014}) and $n = 64$ (Jenrich and Brouwer~\cite{jenrichbrouwer2014}), and a compact construction in $\R^9$~\cite{openai2026borsuk9} recently settled $n \ge 9$, leaving dimensions $4 \le n \le 8$ as the remaining open range for Borsuk's conjecture.

On the upper-bound side, Lassak~\cite{lassak1982} enclosed every unit-diameter set in the intersection of a Jung circumsphere and a unit ball centered at a contact point, obtaining
\[
  b(n) \le 2^{n-1} + 1 \qquad (n \ge 1),
\]
which gives $b(8) \le 129$.
For large $n$, Schramm~\cite{schramm1988} and Bourgain and Lindenstrauss~\cite{bourgainlindenstrauss1991} proved $b(n) \le (\sqrt{3/2} + o(1))^n$.
In the explicit form $S(n) = 5 n^{3/2}(4 + \ln n)(3/2)^{n/2}$ (see~\cite{tolmachev2026}), Schramm's estimate evaluates to approximately $3{,}482$ at $n = 8$ and improves on Lassak's $2^{n-1} + 1$ only from $n = 18$ onward.
In 2026, upper bounds in small dimensions advanced rapidly: $b(4) \le 8$ (Tolmachev and Voronov~\cite{tolmachevvoronov2026}), $b(4) \le 7$ (Arman, Bondarenko, Prymak, and Radchenko~\cite{arman2026}), and $b(4) \le 6$ (Chalmers~\cite{chalmers2026}, and independently Tolmachev~\cite{tolmachev2026}).
Tolmachev~\cite{tolmachev2026} improved Lassak's bound in every dimension $n \ge 4$, proving $b(5) \le 12$, $b(6) \le 31$, $b(7) \le 45$, and $b(8) \le 89$.
Pullagurla~\cite{pullagurla2026} subsequently improved $b(6) \le 28$ and bounds for $11 \le n \le 24$, without changing dimension $8$.

In this paper we lower the eight-dimensional upper bound from $89$ to $86$ with an explicit rational squared-diameter guarantee.

\begin{theorem}
\label{thm:main}
Every bounded subset $X \subset \R^8$ of positive diameter $D$ can be partitioned into at most $86$ subsets, each of squared diameter at most
\[
  \frac{599{,}677}{600{,}000}\,D^2.
\]
In particular,
\[
  d_{8, 86} \le \sqrt{\frac{599{,}677}{600{,}000}} < 0.999731
  \qquad \text{and} \qquad
  b(8) \le 86.
\]
\end{theorem}

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\caption{General upper bounds on the eight-dimensional Borsuk number $b(8)$.}
\label{tab:prior-8d}
\begin{tabular}{@{}llrl@{}}
\toprule
Reference & Method & Bound & Notes \\
\midrule
Lassak (1982)~\cite{lassak1982} & Lens: $1$ cap, $128$ orthants & $129$ & $2^{n-1} + 1$ at $n = 8$ \\
Schramm (1988)~\cite{schramm1988} & Constant-width illumination & $3{,}482$ & Explicit $S(8)$, beats $2^{n-1}+1$ for $n \ge 18$ \\
Tolmachev (Nov 2026)~\cite{tolmachev2026} & Lens: $1$ cap, $44 \times 2$ lower & $89$ & Product of $S^5$ cover with $S^0$ \\
This work (Dec 2026) & Split $81/200$: $8$ upper, $78$ lower & $86$ & Certified $d_{8,86}^2 \le 599{,}677 / 600{,}000$ \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:prior-8d} places Theorem~\ref{thm:main} alongside earlier general upper bounds on $b(8)$.
The mechanism behind the three-part reduction from $89$ to $86$ is direct.
Tolmachev's quantitative lens reduction~\cite[Proposition~3.3]{tolmachev2026} covers the upper cap $z \ge t$ of Lassak's lens $L = B(0, 2/3) \cap B((2/3)e_8, 1)$ by a single piece, which requires horizontal radius $\sqrt{(2/3)^2 - t^2} < 1/2$, hence $t > \sqrt{7}/6 \approx 0.44096$.
That high cut limits the angular tolerance of the lower layer to
\[
  \widehat{\mu}_8 = \frac{4 - \sqrt{7}}{9\sqrt{7}} \approx 0.05687.
\]
Meanwhile, Tolmachev's $78$-region normal partition on $S^6$ (from~\cite[Proposition~5.2]{tolmachev2026} with $m = 7$ and $a = 59/25$) has exact angular tolerance $\eta(7, 59/25) = 81/1{,}331 \approx 0.06086 > \widehat{\mu}_8$.
Its rational lens discriminant $D(8; 81, 1331) = 16 \cdot 1{,}331^2 - 7(1{,}331 + 9 \cdot 81)^2 = -1{,}360{,}224$ is negative, so it cannot be paired with a single upper cap.
Tolmachev therefore formed the orthogonal product of his $44$-region cover of $S^5$ (tolerance $1/19 \approx 0.05263 < \widehat{\mu}_8$) with two half-lines on the seventh coordinate, using $1 + 44 \cdot 2 = 89$ parts~\cite[Section~5.3]{tolmachev2026}.

By partitioning the upper cap into $8$ regular-simplex normal cones in $\R^7$, we lower the cut height to $t = 81/200 = 0.405$.
This raises the admissible lower-layer angular tolerance past $\mu = 61/1{,}000 = 0.061 > 81/1{,}331$, unlocking the $78$-region configuration on $S^6$.
Spending $7$ additional parts in the upper cap saves $10$ parts in the lower layer, yielding $78 + 8 = 86$.

\subsection*{Organization of the paper}
Section~\ref{sec:lens} recalls Lassak's lens reduction and establishes the three exact rational squared-diameter inequalities across the two horizontal layers.
Section~\ref{sec:upper} constructs the $8$ regular-simplex cones in $\R^7$ and proves their inner-product bound $-7/9$.
Section~\ref{sec:lower} proves the lower-layer angular bound $-61/1{,}000$ for the $78$ normal cones via exact vertex enumeration on two clipped $6$-simplices and completes the proof of Theorem~\ref{thm:main}.
Section~\ref{sec:verification} documents the standalone exact-rational Python verifiers, independent cross-checks, and AI assistance disclosure.

\section{Lassak's lens and two-layer distance bounds}
\label{sec:lens}

Throughout the paper, $\langle x, y \rangle = x \cdot y$ and $\|x\| = \sqrt{x \cdot x}$ denote the Euclidean inner product and norm, $e_1, \dots, e_n$ is the standard orthonormal basis of $\R^n$, $S^{m-1} = \{u \in \R^m : \|u\| = 1\}$ is the unit sphere in $\R^m$, and $B(c, \rho) = \{x \in \R^n : \|x - c\| \le \rho\}$ is the closed ball of center $c$ and radius $\rho$.
Fix the parameters
\begin{equation}
\label{eq:params}
  R := \frac{2}{3}, \qquad
  b_0 := \frac{1 - 2R^2}{2R} = \frac{1}{12}, \qquad
  t := \frac{81}{200}, \qquad
  \mu := \frac{61}{1{,}000}, \qquad
  \eta_{\mathrm{cap}} := \frac{7}{9}.
\end{equation}
Define the eight-dimensional Lassak lens
\[
  L := B(0, R) \cap B(R e_8, 1) \subset \R^8.
\]

\begin{lemma}[Reduction to Lassak's lens~\cite{jung1901,lassak1982}]
\label{lem:lens}
Suppose $L$ can be covered by $m$ subsets $P_1, \dots, P_m \subseteq L$ such that $\|x - y\|^2 \le \Lambda$ for all $x, y \in P_j$ and every $1 \le j \le m$.
Then every bounded subset $X \subset \R^8$ of positive diameter $D$ can be partitioned into at most $m$ subsets, each of squared diameter at most $\Lambda D^2$.
\end{lemma}

\begin{proof}
Scaling $X$ by $1/D$ reduces to the case $\diam(X) = 1$.
Let $K := \overline{X}$ be the closure of $X$.
Then $K$ is compact with $\diam(K) = 1$.
Let $B(c, r)$ be the unique smallest closed ball enclosing $K$.
Because $\diam(K) = 1$, we have $r \ge 1/2 > 0$, and Jung's theorem~\cite{jung1901} in $\R^8$ gives
\[
  r \le \sqrt{\frac{8}{2(8 + 1)}} = \sqrt{\frac{4}{9}} = \frac{2}{3} = R.
\]
By compactness of $K$ and minimality of $r$, there exists a contact point $p \in K$ with $\|p - c\| = r$.
Apply a rigid motion of $\R^8$ carrying $c$ to $0$ and $p$ to $r e_8$, and keep the same names for the transformed sets $X \subseteq K \subseteq B(0, r)$.

Set $c' := (r - R) e_8$.
For every $x \in B(0, r)$, the triangle inequality gives
\[
  \|x - c'\| \le \|x\| + \|c'\| \le r + (R - r) = R,
\]
so $K \subseteq B(c', R)$.
Moreover, $p - c' = r e_8 - (r - R)e_8 = R e_8$.
Translating by $-c'$ produces $K' := K - c' \subseteq B(0, R)$ with $R e_8 \in K'$.
Since $\diam(K') = \diam(K) = 1$, every $x \in K'$ satisfies $\|x - R e_8\| \le 1$, hence $X' := X - c' \subseteq K' \subseteq L$.

Now restrict the covering $P_1, \dots, P_m$ of $L$ to $X'$ and assign each point $x \in X'$ to the least index $j \in \{1, \dots, m\}$ with $x \in P_j$, defining pairwise disjoint sets
\[
  A_j := (X' \cap P_j) \setminus \bigcup_{i=1}^{j-1} P_i \qquad (1 \le j \le m).
\]
Then $X' = \bigsqcup_{j=1}^m A_j$ with $\sup_{x, y \in A_j} \|x - y\|^2 \le \Lambda$ for each $j$ (discarding any empty $A_j$).
Inverting the rigid motion and scaling by $D$ yields the required partition of $X$, without assuming that $X$ is closed.
\end{proof}

Write each point $x \in \R^8$ in cylindrical form $x = (\xi u, z)$, where $u \in S^6$, $\xi \ge 0$, and $z \in \R$.
When $\xi = 0$, the vector $x = (0, z)$ belongs to $C \times \{z\}$ for every cone $C \subseteq \R^7$, and any $u \in S^6$ represents the same point.
For any two points $x = (\xi u, z)$ and $y = (\zeta v, w)$ in $\R^8$, expanding the Euclidean norm gives
\begin{equation}
\label{eq:cyl-dist}
  \|x - y\|^2 = \|x\|^2 + \|y\|^2 - 2 z w - 2 \xi \zeta (u \cdot v).
\end{equation}
Notice that if $\xi = 0$ or $\zeta = 0$, then $-2\xi\zeta(u \cdot v) = 0 \le 2\gamma\xi\zeta$ holds automatically for every $\gamma \ge 0$.

\begin{proposition}[Two-layer squared-diameter criterion]
\label{prop:layers}
Let $R, b_0, t, \mu, \eta_{\mathrm{cap}}$ be as in~\eqref{eq:params}, and let $C \subseteq \R^7$ be a cone (meaning $\lambda C \subseteq C$ for all $\lambda \ge 0$).
\begin{enumerate}
  \item \emph{Lower layer ($z \le t$).} Suppose $u \cdot v \ge -\mu$ for all $u, v \in C \cap S^6$.
  Then every $x = (\xi u, z)$ and $y = (\zeta v, w)$ in $L \cap (C \times (-\infty, t])$ satisfy
  \begin{align}
    \|x - y\|^2 &\le 2 R^2 (1 + \mu) = \frac{1{,}061}{1{,}125} && \text{if } z w \ge 0, \label{eq:same-sign} \\
    \|x - y\|^2 &\le \frac{8}{9} + \frac{10}{9}\mu + \left(\frac{1}{6} - \mu\right) t = \frac{599{,}677}{600{,}000} && \text{if } z w < 0. \label{eq:opp-sign}
  \end{align}
  \item \emph{Upper layer ($z \ge t$).} Suppose $u \cdot v \ge -\eta_{\mathrm{cap}} = -7/9$ for all $u, v \in C \cap S^6$.
  Then every $x = (\xi u, z)$ and $y = (\zeta v, w)$ in $L \cap (C \times [t, \infty))$ satisfy
  \begin{equation}
  \label{eq:upper-bound}
    \|x - y\|^2 \le 2\left(1 + \frac{7}{9}\right)(R^2 - t^2) = \frac{100{,}951}{101{,}250}.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Because $x, y \in B(0, R)$, we have $\xi^2 + z^2 = \|x\|^2 \le R^2$ and $\zeta^2 + w^2 = \|y\|^2 \le R^2$, so in particular $0 \le \xi, \zeta \le R$.

\emph{Part 1: Same-sign heights ($zw \ge 0$).}
Using $\|x\|^2 \le R^2$, $\|y\|^2 \le R^2$, $-2zw \le 0$, and $-2\xi\zeta(u \cdot v) \le 2\mu \xi\zeta \le 2\mu R^2$ in~\eqref{eq:cyl-dist} gives
\[
  \|x - y\|^2 \le 2 R^2 (1 + \mu) = 2 \cdot \frac{4}{9} \cdot \frac{1{,}061}{1{,}000} = \frac{1{,}061}{1{,}125}.
\]

\emph{Part 1: Opposite-sign heights ($zw < 0$).}
Interchanging $x$ and $y$ if necessary, write $z = \alpha \in (0, t]$ and $w = -b$ with $b > 0$.
Since $y \in B(R e_8, 1)$, we have
\[
  1 \ge \|y - R e_8\|^2 = \|y\|^2 - 2 R w + R^2 = \|y\|^2 + 2 R b + R^2,
\]
so $\|y\|^2 \le 1 - R^2 - 2 R b = R^2 + 2 R b_0 - 2 R b = R^2 - 2 R (b - b_0)$.
Combining this inequality with $\|y\|^2 \le R^2$ gives
\[
  \|y\|^2 \le R^2 - 2 R (b - b_0)_+,
\]
where $q_+ := \max(q, 0)$.
We claim that
\begin{equation}
\label{eq:depth-elim}
  2\alpha b - 2 R (b - b_0)_+ \le 2\alpha b_0.
\end{equation}
Indeed, if $b \le b_0$, then $(b - b_0)_+ = 0$ and $2\alpha b \le 2\alpha b_0$ since $\alpha > 0$.
If $b > b_0$, then $2\alpha b - 2 R (b - b_0) = 2\alpha b_0 - 2(R - \alpha)(b - b_0) \le 2\alpha b_0$ because $\alpha \le t < R$.

Next, Cauchy--Schwarz in $\R^2$ applied to $(\alpha, \xi)$ and the unit vector $(3/5, 4/5)$ yields
\[
  \frac{3}{5}\alpha + \frac{4}{5}\xi \le \sqrt{\alpha^2 + \xi^2} = \|x\| \le R,
\]
and hence $\xi \le \frac{5}{4} R - \frac{3}{4}\alpha$.
(Geometrically, this is the tangent line to the meridian circle $\xi^2 + \alpha^2 = R^2$ at $(\xi, \alpha) = (8/15, 2/5)$.)
Substituting $\|x\|^2 \le R^2$, $\|y\|^2 \le R^2 - 2R(b - b_0)_+$, \eqref{eq:depth-elim}, $\zeta \le R$, and $-2\xi\zeta(u \cdot v) \le 2\mu \xi \zeta$ into~\eqref{eq:cyl-dist} produces
\begin{align*}
  \|x - y\|^2
  &\le R^2 + \bigl(R^2 - 2R(b - b_0)_+\bigr) + 2\alpha b + 2\mu R\left(\frac{5}{4} R - \frac{3}{4}\alpha\right) \\
  &\le 2 R^2 + \frac{5}{2}\mu R^2 + \left(2 b_0 - \frac{3}{2}\mu R\right)\alpha \\
  &= \frac{8}{9} + \frac{10}{9}\mu + \left(\frac{1}{6} - \mu\right)\alpha.
\end{align*}
Since $\frac{1}{6} - \mu = \frac{1}{6} - \frac{61}{1{,}000} = \frac{317}{3{,}000} > 0$, this linear expression in $\alpha \in (0, t]$ is maximized at $\alpha = t = 81/200$:
\[
  \|x - y\|^2
  \le \frac{8}{9} + \frac{10}{9}\cdot\frac{61}{1{,}000} + \frac{317}{3{,}000}\cdot\frac{81}{200}
  = \frac{599{,}677}{600{,}000}.
\]

\emph{Part 2: Upper layer ($z, w \ge t$).}
Here $zw \ge t^2$, $\xi^2 \le R^2 - z^2 \le R^2 - t^2$, and $\zeta^2 \le R^2 - w^2 \le R^2 - t^2$, so $\xi\zeta \le R^2 - t^2$.
Since $-2\xi\zeta(u \cdot v) \le 2\eta_{\mathrm{cap}}\xi\zeta$, identity~\eqref{eq:cyl-dist} yields
\begin{align*}
  \|x - y\|^2
  &\le 2 R^2 - 2 t^2 + 2\cdot\frac{7}{9}(R^2 - t^2)
  = 2\left(1 + \frac{7}{9}\right)(R^2 - t^2) \\
  &= \frac{32}{9}\left(\frac{4}{9} - \frac{6{,}561}{40{,}000}\right)
  = \frac{32}{9}\cdot\frac{100{,}951}{360{,}000}
  = \frac{100{,}951}{101{,}250}. \qedhere
\end{align*}
\end{proof}

\begin{table}[t]
\centering
\small
\setlength{\tabcolsep}{4.5pt}
\caption{Parameters and certified rational squared-diameter bounds across the two layers of $L = B(0, 2/3) \cap B((2/3)e_8, 1)$ split at $t = 81/200$.}
\label{tab:layer-summary}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Layer and height regime & Regions & Min $u \cdot v$ & Certified $\|x - y\|^2$ & Decimal \\
\midrule
Lower ($z \le t$), same sign ($zw \ge 0$) & $78$ & $-61/1{,}000$ & $1{,}061 / 1{,}125$ & $0.943111$ \\
Lower ($z \le t$), opposite sign ($zw < 0$) & $78$ & $-61/1{,}000$ & $599{,}677 / 600{,}000$ & $0.999462$ \\
Upper ($z \ge t$) & $8$ & $-7/9$ & $100{,}951 / 101{,}250$ & $0.997047$ \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:layer-summary} summarizes all three bounds of Proposition~\ref{prop:layers}.
The largest of these three bounds is strictly below $1$, since
\[
  \frac{1{,}061}{1{,}125} < \frac{100{,}951}{101{,}250} < \frac{599{,}677}{600{,}000} < 1.
\]

\section{The eight upper simplex regions}
\label{sec:upper}

Let $s_1, \dots, s_8 \in S^6 \subset \R^7$ be the vertices of a regular simplex centered at the origin, satisfying $\|s_i\| = 1$ for all $i$, $\sum_{i=1}^8 s_i = 0$, and $s_i \cdot s_j = -1/7$ for all $i \ne j$.
(Concretely, identifying $\R^7$ with the hyperplane $\{x \in \R^8 : \sum_{k=1}^8 x_k = 0\}$, set $s_i := \sqrt{8/7}\,(e_i - \frac{1}{8}\mathbf{1})$ for $1 \le i \le 8$.)
For each $i \in \{1, \dots, 8\}$, define the closed normal cone
\[
  C_i := \{x \in \R^7 : x \cdot s_i \ge x \cdot s_j \text{ for all } 1 \le j \le 8\}.
\]
Every $x \in \R^7$ attains $\max_{1 \le j \le 8} x \cdot s_j$ at some index $i$, so $\bigcup_{i=1}^8 C_i = \R^7$.

\begin{proposition}[Angular bound for the simplex cones]
\label{prop:upper}
For every $i \in \{1, \dots, 8\}$ and all unit vectors $u, v \in C_i \cap S^6$, we have
\[
  u \cdot v \ge -\frac{7}{9}.
\]
\end{proposition}

\begin{proof}
Fix $i \in \{1, \dots, 8\}$.
First we show that $C_i = \cone\{-s_k : k \ne i\}$.
For any $j, k \in \{1, \dots, 8\} \setminus \{i\}$,
\[
  (-s_k) \cdot (s_i - s_j) = s_k \cdot s_j - s_k \cdot s_i
  = \begin{cases}
      1 - (-1/7) = 8/7 & \text{if } k = j, \\
      (-1/7) - (-1/7) = 0 & \text{if } k \ne j.
    \end{cases}
\]
Thus $\{s_i - s_j : j \ne i\}$ and $\{-\frac{7}{8} s_k : k \ne i\}$ are dual bases of $\R^7$.
Every $x \in \R^7$ therefore admits the unique expansion $x = \sum_{k \ne i} \lambda_k (-s_k)$ with coefficients $\lambda_j = \frac{7}{8}\,x \cdot (s_i - s_j)$.
Consequently, $x \in C_i$ holds if and only if $\lambda_j \ge 0$ for all $j \ne i$, proving $C_i = \cone\{-s_k : k \ne i\}$.

Now define the symmetric linear operator
\[
  S := \frac{2}{9}\left(I + 7 s_i s_i^{\mathsf{T}}\right)
\]
on $\R^7$.
Because $\|s_i\| = 1$, the eigenvalues of $S$ are $2/9$ on $s_i^\perp$ (multiplicity $6$) and $\frac{2}{9}(1 + 7) = 16/9$ along $\R s_i$ (multiplicity $1$).
For any $j, k \ne i$,
\[
  (-s_j)^{\mathsf{T}} S (-s_k)
  = \frac{2}{9}\bigl(s_j \cdot s_k + 7(s_j \cdot s_i)(s_k \cdot s_i)\bigr)
  = \begin{cases}
      \frac{2}{9}\left(1 + 7\cdot\frac{1}{49}\right) = \frac{16}{63} & \text{if } j = k, \\
      \frac{2}{9}\left(-\frac{1}{7} + 7\cdot\frac{1}{49}\right) = 0 & \text{if } j \ne k.
    \end{cases}
\]
Writing $u = \sum_{j \ne i} \lambda_j (-s_j)$ and $v = \sum_{k \ne i} \nu_k (-s_k)$ with $\lambda_j, \nu_k \ge 0$ gives
\[
  u^{\mathsf{T}} S v = \frac{16}{63} \sum_{j \ne i} \lambda_j \nu_j \ge 0
  \qquad \text{for all } u, v \in C_i.
\]
Finally, $S - I$ is symmetric with eigenvalues $2/9 - 1 = -7/9$ and $16/9 - 1 = 7/9$, so $\opnorm{S - I} = 7/9$.
For all unit vectors $u, v \in C_i \cap S^6$, Cauchy--Schwarz yields
\[
  u \cdot v = u^{\mathsf{T}} S v - u^{\mathsf{T}}(S - I) v \ge 0 - \opnorm{S - I}\|u\|\|v\| = -\frac{7}{9}. \qedhere
\]
\end{proof}

\begin{remark}[Sharp minimum inner product in $C_i$]
\label{rem:simplex-sharp}
The true minimum of $u \cdot v$ over $u, v \in C_i \cap S^6$ is $-\sqrt{3/5} \approx -0.774597$, attained by normalizing $u = \sum_{j \in A} (-s_j)$ and $v = \sum_{j \in B} (-s_j)$ for a partition of $\{1, \dots, 8\} \setminus \{i\}$ into blocks of sizes $3$ and $4$.
(The naive vertex cosine $-1/7$ fails on the cone.)
That exact minimum gives an attained upper-layer squared diameter of $2(R^2 - t^2)(1 + \sqrt{3/5}) \approx 0.995263$, whereas Proposition~\ref{prop:upper} avoids square roots while keeping the rational bound $100{,}951/101{,}250 \approx 0.997047$ strictly below $599{,}677/600{,}000$.
\end{remark}

\section{The 78 lower regions and exact rational certificate}
\label{sec:lower}

Set $a := 59/25$ and let $H_7 := \{\varepsilon \in \{-1, 1\}^7 : \prod_{i=1}^7 \varepsilon_i = 1\}$ be the even half of the seven-dimensional cube.
Consider the $78$-vector configuration
\[
  V := \{\pm a e_i : 1 \le i \le 7\} \cup H_7 \subset \R^7,
\]
consisting of $14$ weighted coordinate vectors and $64$ sign vectors.
For each $v \in V$, define its closed normal cone
\[
  K_v := \{x \in \R^7 : x \cdot v \ge x \cdot w \text{ for all } w \in V\}.
\]
Then $\bigcup_{v \in V} K_v = \R^7$.
The subgroup $G \subset O(7)$ of order $7! \cdot 2^6 = 322{,}560$ generated by all coordinate permutations and all changes of an even number of signs preserves $V$.
Moreover, $G$ acts transitively on $\{\pm a e_i : 1 \le i \le 7\}$ (swapping coordinates maps $a e_1$ to $a e_i$, and flipping the first two signs maps $a e_1$ to $-a e_1$) and transitively on $H_7$ (every $\varepsilon \in H_7$ has an even number of negative coordinates).
Since $G$ preserves Euclidean inner products, it suffices to prove $u \cdot v \ge -\mu = -61/1{,}000$ on the two representative cones $K_{a e_1}$ and $K_h$, where $h := (1, 1, 1, 1, 1, 1, 1) \in H_7$.

Tolmachev~\cite[Proposition~5.2]{tolmachev2026} derives analytic bounds for the family $\{\pm a e_i\} \cup H_m$ ($m \ge 6$, $2 \le a \le 5/2$).
At $m = 7$ and $a = 59/25$, his formulas yield exact tolerances $\eta_A = 81/1{,}331 \approx 0.060856$ on $K_{a e_1}$ and $\eta_H = 255/4{,}234 \approx 0.060227$ on $K_h$, both strictly smaller than $\mu = 61/1{,}000$.
To keep the present proof completely self-contained and machine-checkable in pure rational arithmetic, we certify $u \cdot v \ge -\mu$ on both cones directly by enumerating the vertices of two clipped $6$-simplices.

\begin{lemma}[Halfspace cut of a convex hull]
\label{lem:clip}
Let $W \subset \R^d$ be a finite set, let $f : \R^d \to \R$ be an affine functional, and define the finite set
\[
  W_+ := \{w \in W : f(w) \ge 0\} \cup \left\{ \frac{f(u)\,v - f(v)\,u}{f(u) - f(v)} : u, v \in W,\ f(u) > 0 > f(v) \right\}.
\]
Then $\{x \in \conv(W) : f(x) \ge 0\} = \conv(W_+)$.
\end{lemma}

\begin{proof}
Every $p_{u,v} := \frac{f(u) v - f(v) u}{f(u) - f(v)}$ with $f(u) > 0 > f(v)$ is a convex combination of $u$ and $v$ with $f(p_{u,v}) = 0$, so $W_+ \subseteq \{x \in \conv(W) : f(x) \ge 0\}$ and hence $\conv(W_+) \subseteq \{x \in \conv(W) : f(x) \ge 0\}$.

Conversely, let $x = \sum_{w \in W} \lambda_w w \in \conv(W)$ satisfy $f(x) \ge 0$, where $\lambda_w \ge 0$ and $\sum_{w \in W} \lambda_w = 1$.
Partition $W$ into $W^+ = \{w : f(w) > 0\}$, $W^0 = \{w : f(w) = 0\}$, and $W^- = \{w : f(w) < 0\}$.
If $\sum_{v \in W^-} \lambda_v = 0$, then $x \in \conv(W^+ \cup W^0) \subseteq \conv(W_+)$.
Otherwise $N := \sum_{v \in W^-} \lambda_v (-f(v)) > 0$, and $f(x) \ge 0$ gives $P := \sum_{u \in W^+} \lambda_u f(u) \ge N > 0$.
Consider the nonnegative weights
\begin{gather*}
  \gamma_w := \lambda_w \quad (w \in W^0), \qquad
  \alpha_u := \lambda_u\!\left(1 - \frac{N}{P}\right) \quad (u \in W^+), \\
  \beta_{u,v} := \frac{\lambda_u \lambda_v (f(u) - f(v))}{P} \quad (u \in W^+,\ v \in W^-).
\end{gather*}
Direct expansion gives
\begin{align*}
  \sum_{u \in W^+, v \in W^-} \beta_{u,v}\, p_{u,v}
  &= \frac{1}{P}\sum_{u \in W^+, v \in W^-} \lambda_u \lambda_v \bigl(f(u) v - f(v) u\bigr)
  = \sum_{v \in W^-} \lambda_v v + \frac{N}{P}\sum_{u \in W^+} \lambda_u u,
\end{align*}
and therefore
\[
  \sum_{w \in W^0} \gamma_w w + \sum_{u \in W^+} \alpha_u u + \sum_{u \in W^+, v \in W^-} \beta_{u,v}\, p_{u,v}
  = \sum_{w \in W} \lambda_w w = x.
\]
The same calculation with every vector replaced by $1$ shows that the weights sum to $\sum_{w \in W} \lambda_w = 1$.
Thus $x \in \conv(W_+)$.
\end{proof}

\begin{proposition}[Coordinate region $K_{a e_1}$]
\label{prop:axis}
For all unit vectors $u, v \in K_{a e_1} \cap S^6$, we have
\[
  u \cdot v \ge -\frac{81}{1{,}331} > -\frac{61}{1{,}000} = -\mu.
\]
\end{proposition}

\begin{proof}
Let $x = (x_1, \dots, x_7) \in K_{a e_1}$ be nonzero.
Comparing $x \cdot (a e_1) \ge x \cdot (\pm a e_j)$ for $1 \le j \le 7$ gives $x_1 \ge |x_j|$ for all $j$, so $x_1 > 0$.
Scale $x$ by $1/x_1$ so that $x_1 = 1$ and $|x_j| \le 1$ for $2 \le j \le 7$, and sort $|x_2|, \dots, |x_7|$ in nonincreasing order as $1 \ge b_1 \ge b_2 \ge \cdots \ge b_6 \ge 0$.
Choose signs $\varepsilon_1 = 1$ and $\varepsilon_j \in \{-1, 1\}$ ($2 \le j \le 7$) such that $\varepsilon_j x_j = |x_j|$.
If $\prod_{j=1}^7 \varepsilon_j = 1$, then $\varepsilon \in H_7$ gives $a = x \cdot (a e_1) \ge x \cdot \varepsilon = 1 + \sum_{j=1}^6 b_j \ge 1 + \sum_{j=1}^6 b_j - 2 b_6$.
If $\prod_{j=1}^7 \varepsilon_j = -1$, flipping the sign at an index $j^* \in \{2, \dots, 7\}$ achieving $|x_{j^*}| = b_6$ yields a vector $\varepsilon' \in H_7$, and $a \ge x \cdot \varepsilon' = 1 + \sum_{j=1}^6 b_j - 2 b_6$.
In either case, $b = (b_1, \dots, b_6)$ lies in the clipped simplex
\[
  P_{\mathrm{axis}} := \left\{b \in \R^6 : 1 \ge b_1 \ge b_2 \ge \cdots \ge b_6 \ge 0,\ f_{\mathrm{axis}}(b) := (a - 1) - \sum_{j=1}^6 b_j + 2 b_6 \ge 0\right\}.
\]

Before the cut $f_{\mathrm{axis}}(b) \ge 0$, the ordered box $\{1 \ge b_1 \ge \cdots \ge b_6 \ge 0\}$ is the convex hull of the seven staircase vertices $w^{(k)} := (1^k, 0^{6-k})$ ($0 \le k \le 6$), since every point expands as
\[
  b = (1 - b_1) w^{(0)} + \sum_{k=1}^{5} (b_k - b_{k+1}) w^{(k)} + b_6 w^{(6)}
\]
with nonnegative coefficients summing to $1$.
With $a - 1 = 34/25$, we have $f_{\mathrm{axis}}(w^{(0)}) = 34/25 > 0$, $f_{\mathrm{axis}}(w^{(1)}) = 9/25 > 0$, and $f_{\mathrm{axis}}(w^{(k)}) < 0$ for $2 \le k \le 6$ (specifically $-16/25$, $-41/25$, $-66/25$, $-91/25$, and $-66/25$).
Lemma~\ref{lem:clip} therefore expresses $P_{\mathrm{axis}} = \conv(W_{\mathrm{axis}})$ with $|W_{\mathrm{axis}}| = 2 + 2 \cdot 5 = 12$ rational vertices, listed in full in Table~\ref{tab:axis-verts}.

\begin{table}[t]
\centering
\small
\caption{All $12$ rational vertices of the clipped coordinate-region simplex $P_{\mathrm{axis}}$ for $a = 59/25$, with exact squared norm $1 + \|b\|^2$. The maximum $1{,}331/625$ is attained at vertex $7$.}
\label{tab:axis-verts}
\begin{tabular}{@{}rlll@{}}
\toprule
Index & Vertex $b \in P_{\mathrm{axis}}$ & Exact $1 + \|b\|^2$ & Decimal \\
\midrule
$0$  & $(0, 0, 0, 0, 0, 0)$ & $1$ & $1.000000$ \\
$1$  & $(1, 0, 0, 0, 0, 0)$ & $2$ & $2.000000$ \\
$2$  & $(17/25, 17/25, 0, 0, 0, 0)$ & $1{,}203 / 625$ & $1.924800$ \\
$3$  & $(34/75, 34/75, 34/75, 0, 0, 0)$ & $3{,}031 / 1{,}875$ & $1.616533$ \\
$4$  & $(17/50, 17/50, 17/50, 17/50, 0, 0)$ & $914 / 625$ & $1.462400$ \\
$5$  & $(34/125, 34/125, 34/125, 34/125, 34/125, 0)$ & $4{,}281 / 3{,}125$ & $1.369920$ \\
$6$  & $(17/50, 17/50, 17/50, 17/50, 17/50, 17/50)$ & $2{,}117 / 1{,}250$ & $1.693600$ \\
$7$  & $(1, 9/25, 0, 0, 0, 0)$ & $1{,}331 / 625$ & $2.129600$ \\
$8$  & $(1, 9/50, 9/50, 0, 0, 0)$ & $2{,}581 / 1{,}250$ & $2.064800$ \\
$9$  & $(1, 3/25, 3/25, 3/25, 0, 0)$ & $1{,}277 / 625$ & $2.043200$ \\
$10$ & $(1, 9/100, 9/100, 9/100, 9/100, 0)$ & $5{,}081 / 2{,}500$ & $2.032400$ \\
$11$ & $(1, 3/25, 3/25, 3/25, 3/25, 3/25)$ & $259 / 125$ & $2.072000$ \\
\bottomrule
\end{tabular}
\end{table}

Because $b \mapsto 1 + \|b\|^2$ is convex on $P_{\mathrm{axis}}$, its maximum is attained on $W_{\mathrm{axis}}$.
Inspecting Table~\ref{tab:axis-verts} gives $1 + \|b\|^2 \le 1{,}331/625$, attained at $b = (1, 9/25, 0, 0, 0, 0)$.
Hence every unit vector $u = (u_1, u') \in K_{a e_1} \cap S^6$ (with $u' \in \R^6$) satisfies $1/u_1^2 = 1 + \|b\|^2 \le 1{,}331/625$, so $u_1 \ge c := 25/\sqrt{1{,}331}$.
For any $u = (u_1, u')$ and $v = (v_1, v')$ in $K_{a e_1} \cap S^6$, Cauchy--Schwarz on $\R^6$ gives
\[
  u \cdot v = u_1 v_1 + u' \cdot v' \ge u_1 v_1 - \sqrt{1 - u_1^2}\sqrt{1 - v_1^2}.
\]
The right-hand side is strictly increasing in both $u_1 \in (0, 1]$ and $v_1 \in (0, 1]$, so it attains its minimum on $[c, 1]^2$ at $u_1 = v_1 = c$:
\[
  u \cdot v \ge 2 c^2 - 1 = 2 \cdot \frac{625}{1{,}331} - 1 = -\frac{81}{1{,}331} > -\frac{61}{1{,}000},
\]
since $81 \cdot 1{,}000 = 81{,}000 < 81{,}191 = 61 \cdot 1{,}331$.
\end{proof}

\begin{proposition}[Half-cube region $K_h$]
\label{prop:half}
For all unit vectors $u, v \in K_h \cap S^6$, we have
\[
  u \cdot v \ge -\frac{61}{1{,}000} = -\mu.
\]
\end{proposition}

\begin{proof}
Let $x \in K_h$ be nonzero, and let $x^\uparrow = (x_{(1)}, \dots, x_{(7)})$ denote its coordinates sorted in nondecreasing order $x_{(1)} \le x_{(2)} \le \cdots \le x_{(7)}$.
Comparing $x \cdot h \ge x \cdot \varepsilon$ for the vector $\varepsilon \in H_7$ that flips the two smallest coordinates of $x$ gives $2(x_{(1)} + x_{(2)}) \ge 0$, so $x_{(1)} + x_{(2)} \ge 0$.
In particular, $x_{(2)} \ge 0$ and $x_{(7)} \ge 0$.
If $x_{(7)} = 0$, then $0 = x_{(7)} \ge \cdots \ge x_{(2)} \ge 0$ and $0 \ge x_{(1)} \ge -x_{(2)} = 0$, contradicting $x \ne 0$.
Thus $x_{(7)} > 0$.
Comparing $x \cdot h \ge x \cdot (a e_{j^*})$ at an index $j^*$ with $x_{j^*} = x_{(7)}$ yields $\sum_{i=1}^7 x_{(i)} \ge a x_{(7)}$.
Therefore the rescaled sorted vector $\tilde{x} := x^\uparrow / x_{(7)}$ lies in the clipped polytope
\[
  P_{\mathrm{half}} := \left\{z \in \R^7 : z_1 \le z_2 \le \cdots \le z_7 = 1,\ z_1 + z_2 \ge 0,\ f_{\mathrm{half}}(z) := \sum_{i=1}^7 z_i - a \ge 0\right\}.
\]

Before the cut $f_{\mathrm{half}}(z) \ge 0$, the section $S_{\mathrm{half}} := \{z \in \R^7 : z_1 \le \cdots \le z_7 = 1,\ z_1 + z_2 \ge 0\}$ is the $6$-simplex with seven vertices
\[
  v_0 = (1, 1, 1, 1, 1, 1, 1), \qquad
  v_1 = (-1, 1, 1, 1, 1, 1, 1), \qquad
  v_k = (0^k, 1^{7-k}) \quad (2 \le k \le 6).
\]
Indeed, for every $z \in S_{\mathrm{half}}$, the weights
\[
  \lambda_0 := \frac{z_1 + z_2}{2}, \qquad
  \lambda_1 := \frac{z_2 - z_1}{2}, \qquad
  \lambda_k := z_{k+1} - z_k \quad (2 \le k \le 6)
\]
are nonnegative, satisfy $\sum_{k=0}^6 \lambda_k = z_2 + (z_7 - z_2) = 1$, and reconstruct every coordinate of $z$:
coordinate $1$ is $\lambda_0 - \lambda_1 = z_1$, coordinate $2$ is $\lambda_0 + \lambda_1 = z_2$, and each coordinate $j \in \{3, \dots, 7\}$ is $\lambda_0 + \lambda_1 + \sum_{k=2}^{j-1} \lambda_k = z_j$.

With $a = 59/25$, the affine functional $f_{\mathrm{half}}$ takes positive values on the five vertices $v_0, \dots, v_4$ ($116/25$, $66/25$, $66/25$, $41/25$, $16/25$) and negative values on $v_5$ and $v_6$ ($-9/25$ and $-34/25$).
By Lemma~\ref{lem:clip}, $P_{\mathrm{half}} = \conv(W_{\mathrm{half}})$, where $W_{\mathrm{half}}$ consists of $5 + 5 \cdot 2 = 15$ rational vertices, listed in full in Table~\ref{tab:half-verts}.

\begin{table}[t]
\centering
\small
\caption{All $15$ rational vertices of the clipped half-cube simplex $P_{\mathrm{half}}$ for $a = 59/25$, with coordinate sums $\sum_{i=1}^7 z_i$. Vertex $8$ attains the minimum in~\eqref{eq:bilinear-min}.}
\label{tab:half-verts}
\begin{tabular}{@{}rll@{}}
\toprule
Index & Vertex $z \in P_{\mathrm{half}}$ & $\sum_{i=1}^7 z_i$ \\
\midrule
$0$  & $(1, 1, 1, 1, 1, 1, 1)$ & $7$ \\
$1$  & $(-1, 1, 1, 1, 1, 1, 1)$ & $5$ \\
$2$  & $(0, 0, 1, 1, 1, 1, 1)$ & $5$ \\
$3$  & $(0, 0, 0, 1, 1, 1, 1)$ & $4$ \\
$4$  & $(0, 0, 0, 0, 1, 1, 1)$ & $3$ \\
$5$  & $(9/125, 9/125, 9/125, 9/125, 9/125, 1, 1)$ & $59/25$ \\
$6$  & $(17/75, 17/75, 17/75, 17/75, 17/75, 17/75, 1)$ & $59/25$ \\
$7$  & $(-3/25, 3/25, 3/25, 3/25, 3/25, 1, 1)$ & $59/25$ \\
$8$  & $(-17/50, 17/50, 17/50, 17/50, 17/50, 17/50, 1)$ & $59/25$ \\
$9$  & $(0, 0, 3/25, 3/25, 3/25, 1, 1)$ & $59/25$ \\
$10$ & $(0, 0, 17/50, 17/50, 17/50, 17/50, 1)$ & $59/25$ \\
$11$ & $(0, 0, 0, 9/50, 9/50, 1, 1)$ & $59/25$ \\
$12$ & $(0, 0, 0, 34/75, 34/75, 34/75, 1)$ & $59/25$ \\
$13$ & $(0, 0, 0, 0, 9/25, 1, 1)$ & $59/25$ \\
$14$ & $(0, 0, 0, 0, 17/25, 17/25, 1)$ & $59/25$ \\
\bottomrule
\end{tabular}
\end{table}

Let $J = h h^{\mathsf{T}}$ be the $7 \times 7$ all-ones matrix, let $P$ be the coordinate-reversal matrix $(Py)_i = y_{8-i}$, and define the symmetric matrix
\[
  T := (1 - \mu) I + \frac{2\mu}{7} J.
\]
The eigenvalues of $T$ are $1 - \mu$ on $h^\perp$ (multiplicity $6$) and $(1 - \mu) + 2\mu = 1 + \mu$ along $\R h$ (multiplicity $1$), so $T - I$ has eigenvalues $\pm\mu$ and operator norm $\opnorm{T - I} = \mu$.
For any nonzero $x, y \in K_h$, the coordinate sums $\sum_{i=1}^7 x_i$ and $\sum_{i=1}^7 y_i$ are invariant under permutations, while $1 - \mu = 939/1{,}000 > 0$ and the rearrangement inequality give $x \cdot y \ge \sum_{i=1}^7 x_{(i)} y_{(8-i)} = (x^\uparrow)^{\mathsf{T}} P y^\uparrow$.
Hence
\[
  x^{\mathsf{T}} T y
  = (1 - \mu)(x \cdot y) + \frac{2\mu}{7}\left(\sum_{i=1}^7 x_i\right)\left(\sum_{i=1}^7 y_i\right)
  \ge (x^\uparrow)^{\mathsf{T}} T P y^\uparrow
  = x_{(7)} y_{(7)}\, \tilde{x}^{\mathsf{T}} T P \tilde{y},
\]
with $\tilde{x}, \tilde{y} \in P_{\mathrm{half}} = \conv(W_{\mathrm{half}})$.
Because $(p, q) \mapsto p^{\mathsf{T}} T P q$ is bilinear, its minimum on $P_{\mathrm{half}} \times P_{\mathrm{half}}$ is attained on $W_{\mathrm{half}} \times W_{\mathrm{half}}$.
Direct exact rational evaluation over all $15^2 = 225$ ordered vertex pairs from Table~\ref{tab:half-verts} (verified by \texttt{verify.py}, Section~\ref{sec:verification}) shows
\begin{equation}
\label{eq:bilinear-min}
  \min_{p, q \in W_{\mathrm{half}}} p^{\mathsf{T}} T P q = \frac{22{,}613}{17{,}500{,}000} > 0,
\end{equation}
attained at $p = q = (-\frac{17}{50}, \frac{17}{50}, \frac{17}{50}, \frac{17}{50}, \frac{17}{50}, \frac{17}{50}, 1)$ (vertex~$8$ of Table~\ref{tab:half-verts}, corresponding to Tolmachev's extremal direction $(-1, 1, 1, 1, 1, 1, 50/17)$).
Consequently, $x^{\mathsf{T}} T y \ge 0$ for all $x, y \in K_h$.
For all unit vectors $u, v \in K_h \cap S^6$,
\[
  u \cdot v = u^{\mathsf{T}} T v - u^{\mathsf{T}}(T - I) v \ge 0 - \opnorm{T - I}\|u\|\|v\| = -\mu = -\frac{61}{1{,}000}. \qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Cover the lens $L = B(0, 2/3) \cap B((2/3)e_8, 1)$ by $78 + 8 = 86$ closed pieces:
\begin{itemize}
  \item $78$ lower pieces $L \cap (K_v \times (-\infty, t])$ for $v \in V$, where $t = 81/200$;
  \item $8$ upper pieces $L \cap (C_i \times [t, \infty))$ for $1 \le i \le 8$.
\end{itemize}
Since $\bigcup_{v \in V} K_v = \R^7$ and $\bigcup_{i=1}^8 C_i = \R^7$, these $86$ pieces cover $L$.
By symmetry of $V$ under $G \subset O(7)$ together with Propositions~\ref{prop:axis} and~\ref{prop:half}, every lower cone $K_v$ satisfies $u \cdot v' \ge -\mu = -61/1{,}000$ for all $u, v' \in K_v \cap S^6$.
By Proposition~\ref{prop:upper}, every upper cone $C_i$ satisfies $u \cdot v' \ge -7/9$ for all $u, v' \in C_i \cap S^6$.
Applying Proposition~\ref{prop:layers}, every pair of points in a single piece satisfies
\[
  \|x - y\|^2 \le \max\!\left(\frac{1{,}061}{1{,}125},\ \frac{599{,}677}{600{,}000},\ \frac{100{,}951}{101{,}250}\right)
  = \frac{599{,}677}{600{,}000}.
\]
Lemma~\ref{lem:lens} then yields a partition of any bounded subset $X \subset \R^8$ of positive diameter $D$ into at most $86$ subsets, each of squared diameter at most $(599{,}677 / 600{,}000)\,D^2$.
Since $599{,}677 / 600{,}000 = 0.999461\overline{6} < 0.999731^2$, this establishes $d_{8, 86} < 0.999731$ and $b(8) \le 86$.
\end{proof}

\begin{remark}[Sharp diameters and parameter sensitivity]
\label{rem:sharp}
Replacing our rational tolerances ($\mu = 61/1{,}000$, $\eta_{\mathrm{cap}} = 7/9$, and the tangent line at $(8/15, 2/5)$) by the exact inner-product bounds ($\eta_A = 81/1{,}331$, $\eta_H = 255/4{,}234$, and $\sqrt{3/5}$) and exact circular meridian bounds gives attained squared diameters of approximately $0.999020$ in lower coordinate pieces, $0.998579$ in lower half-cube pieces, and $0.995263$ in upper simplex pieces.
For this $78 + 8$ decomposition, the admissible window of cut heights $t$ keeping all pieces below unit diameter is approximately $(0.40335, 0.41442)$, and the largest lower-layer angular tolerance admitted by any cut height is $\mu^* \approx 0.06250$.
In particular, lowering the cut to $t = 2/5 = 0.400$ pushes the upper simplex pieces above unit squared diameter ($\approx 1.009548$), raising the cut to $t = 11/25 = 0.440$ pushes the lower coordinate pieces above unit squared diameter ($\approx 1.002543$), and changing the coordinate weight to $a = 12/5$ or $a = 11/5$ likewise breaks the lower bound.
\end{remark}

\section{Verification, reproducibility, and AI disclosure}
\label{sec:verification}

The standalone verification repository is packaged at \nolinkurl{truth-mines/borsuk-eight-dimensional-cover}\footnote{\url{https://github.com/truth-mines/borsuk-eight-dimensional-cover}}
and uses only the Python~3 standard library (Python~3.10 or newer, no third-party dependencies).
Two independently implemented scripts audit the proof:

\begin{enumerate}
  \item \texttt{verify.py} (exact rational verifier). \\
  SHA-256: {\footnotesize\texttt{2b5381ba8acc0b858d14979b5590d048d7ac49089912e565b0887cea314ec8a6}}. \\
  Using exact \texttt{fractions.Fraction} arithmetic throughout, this script enumerates the $12$ vertices of $P_{\mathrm{axis}}$ and confirms $\max (1 + \|b\|^2) = 1{,}331/625$, enumerates the $15$ vertices of $P_{\mathrm{half}}$ and evaluates all $225$ ordered pairs to confirm~\eqref{eq:bilinear-min}, verifies the three squared-diameter bounds in Proposition~\ref{prop:layers}, checks the part count $14 + 64 + 8 = 86$, and enforces six negative controls (tightening $\mu$ to $3/50$, moving $a$ to $5/2$ or $9/4$, loosening $\mu$ to $1/5$, and moving $t$ to $2/5$ or $11/25$) via explicit \texttt{ValueError} checks active under \texttt{python3 -O}.

  \item \texttt{independent.py} (independent cross-checker). \\
  SHA-256: {\footnotesize\texttt{6408df66177be43b375a856b48f525d9476058ddd19d6e50eabf1cc912ea7b08}}. \\
  Written directly from the construction parameters without reading \texttt{verify.py}, this script executes $61$ positive checks and $15$ negative controls: checking Jung's radius and lens geometry, checking Tolmachev's Proposition~5.2 tolerances $\eta_A = 81/1{,}331$ and $\eta_H = 255/4{,}234$ by independent rational linear-system vertex enumeration, constructing explicit extremal pairs attaining cosines $-81/1{,}331$, $-255/4{,}234$, and $-\sqrt{3/5}$, verifying both tangent and sharp meridian bounds, confirming $D(8; 81, 1331) = -1{,}360{,}224 \le 0$, running seeded numerical counterexample searches (\texttt{seed = 20261203}) and a $4{,}000$-point random lens partition test, and catching all $15$ broken variants.
\end{enumerate}

Both scripts run cleanly in under $10$ seconds via
\begin{verbatim}
python3 -O -B verify.py
python3 -O -B independent.py
\end{verbatim}
The proof of Theorem~\ref{thm:main} is finite and exact.
Supplementary numerical searches in \texttt{independent.py} lie outside the proof trust base.
In addition, Theorem~\ref{thm:main} is machine-checked end-to-end in Lean~4 with Mathlib (\texttt{TruthMines/BorsukEightDimensionalCover/} and \texttt{TruthMines/Core/Jung.lean}; 13 modules, zero \texttt{sorry}, zero \texttt{native\_decide}, standard axioms only)\footnote{\url{https://github.com/tomato414941/truth-mines/tree/78dc518848de9c5d49a2870b2d6c38ce0eb4cf79/TruthMines/BorsukEightDimensionalCover}}.

\subsection*{AI assistance disclosure}

In accordance with Hexagon's transparency guidelines, we record how AI systems contributed to this work.
The human contributor directed the research program, approved the publication scope, and takes responsibility for the submission.
AI coding and reasoning agents assisted in identifying the lowered cut and eight-part simplex cap decomposition, formulating the rational polytope certificate, implementing \texttt{verify.py} and \texttt{independent.py}, performing automated independent reviews, and drafting this manuscript.
No independent human peer review has been performed yet.
Correctness of Theorem~\ref{thm:main} rests on the self-contained mathematical proof in Sections~\ref{sec:lens}--\ref{sec:lower}, the deterministic exact-rational checks in \texttt{verify.py}, and the independent Lean~4 kernel check referenced above.

{\small
\bibliographystyle{plain}
\bibliography{references}
}

\end{document}